\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem*{lemmaA}{Lemma A}
\newtheorem{fact}{Fact}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\eps}{\varepsilon}
\renewcommand{\H}{\mathcal{H}}
\newcommand{\X}{\mathcal{X}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\DIS}{\mathrm{DIS}}
\newcommand{\err}{\mathrm{err}}
\newcommand{\FN}{\mathrm{FN}}
\newcommand{\FP}{\mathrm{FP}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\est}{\mathrm{est}}
\newcommand{\wb}{w_{\mathrm{best}}}

\title{Active Learning from Positive and Unlabeled Examples:\\ Label Complexity Linear in the Disagreement Coefficient}
\hypersetup{pdftitle={Active Learning from Positive and Unlabeled Examples: Label Complexity Linear in the Disagreement Coefficient},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In active learning from positive and unlabeled examples, a queried point answers ``positive'' only if its label is $1$ and an independent coin of bias $\omega$ succeeds; otherwise the query gives no feedback. For a class of VC dimension $d$ with disagreement coefficient $\theta$, the previous best bound on the number of label requests, in the realizable setting with a known positive rate $\pi$, is $O(\ln(1/\eps)\,\theta^2(d\ln\theta+\ln\ln(1/\eps)+\ln(1/\delta))/\omega)$, and whether $\theta^2$ can be reduced to $\theta$ was stated as an open question. We show that it can: $O(\ln(1/\eps)\,\theta(d\ln2\theta+\ln\ln(1/\eps)+\ln(1/\delta))/\omega)$ requests suffice. This holds for the known algorithm without any change, and also for a variant that does not know $\pi$. If both $\pi$ and $\omega$ are unknown, the same bound holds for $\pi\ge\eps$, without the additional term of order $1/\pi^2$ of the previous bound, and with an extra factor $\eps/\pi$ for $0<\pi<\eps$. We also give a lower bound: for VC dimension $1$ there are instances with $\theta$ of any prescribed order on which $\Omega(\theta\ln(1/\eps)/(\omega\ln\theta))$ requests are necessary, even if the distribution, $\pi$ and $\omega$ are known. So the exponent $1$ of $\theta$ is optimal.
\end{abstract}

\section{Introduction}

In learning from positive and unlabeled examples, only positively labeled points can ever be identified as such. The active version of this problem was given a formal analysis in~\cite{src}. The learner has a pool of unlabeled points and may query a point $x$. If the label of $x$ is $1$, an independent coin with success probability $\omega\in(0,1]$ is tossed, and the learner receives the answer ``positive'' if the coin succeeds. In all other cases it receives the answer $\star$, which does not distinguish a negative label from an unsuccessful coin. The cost is the number of queries, also called label requests.

The bounds in~\cite{src} are expressed by the disagreement coefficient $\theta$, a standard quantity in active learning~\cite{hanneke07} (defined in Section~\ref{sec:prelim}). Let $\H$ be the hypothesis class, $d$ its VC dimension, and $\pi$ the probability that the label is $1$. As of version~1 of~\cite{src} (2 February 2026), the results are as follows. If $\pi$ is known, a learner reaches error at most $\eps$ with probability at least $1-\delta$ after
\begin{equation}\label{eq:known}
O\Big(\frac{\ln(1/\eps)\,\theta^2\,\big(d\ln\theta+\ln\ln(1/\eps)+\ln(1/\delta)\big)}{\omega}\Big)
\end{equation}
queries (Theorem~4.3 there). If $\pi$ and $\omega$ are unknown, the bound has the additional term
\begin{equation}\label{eq:known2}
O\Big(\frac{\theta\,\big(d\ln(\theta/\pi)+\ln(1/\delta)\big)}{\pi^2\,\omega}\Big)
\end{equation}
(Theorem~5.5 there). For ordinary active learning, where every query reveals the label, the classical disagreement-based algorithm~\cite{cal} has the label complexity $O(\ln(1/\eps)\,\theta(d\ln\theta+\ln\ln(1/\eps)+\ln(1/\delta)))$~\cite{hanneke09}, which is linear in $\theta$. The factor $1/\omega$ is natural, since at most a fraction $\omega$ of the queries is answered. Section~6 of~\cite{src} asks whether the dependence $\theta^2$ is fundamental or can be reduced to $\theta$. It gives no lower bound for the active problem.

\paragraph{Results.}
We show that a linear dependence on $\theta$ is sufficient, and that the exponent $1$ cannot be lowered. The following statements are informal; the precise versions, with explicit constants, are Theorems~\ref{thm:one} to~\ref{thm:lower}.
\begin{itemize}
\item \emph{Unknown $\pi$, known lower bound $w\le\omega$} (Theorem~\ref{thm:one}). There is a learner with
\[
O\Big(\frac{\ln(1/\eps)\,\theta\,\big(d\ln2\theta+\ln\ln(1/\eps)+\ln(1/\delta)\big)}{w}\Big)
\]
queries. There is no term in $\pi$, and $\theta$ can be replaced by the smaller quantity $\theta_\eps$ in which only radii $r\ge\eps$ are considered.
\item \emph{Known $\pi$} (Theorem~\ref{thm:two}). Algorithm~1 of~\cite{src}, unchanged, satisfies the same bound with $w=\omega$, with the disagreement coefficient $\theta$ of~\cite{src}.
\item \emph{Unknown $\pi$ and $\omega$} (Theorem~\ref{thm:three}). If $\pi>0$, the same bound with $w=\omega\min(1,\pi/\eps)$ holds. For $\pi\ge\eps$ the term~\eqref{eq:known2} is therefore not needed. The learner does not have to know whether $\pi\ge\eps$.
\item \emph{Lower bound} (Theorem~\ref{thm:lower}). For all $k\ge8$, $\omega\in(0,1]$ and $\eps\le1/(8k)$ there are a distribution and a class of VC dimension $1$ with $k/2\le\theta\le k$ for which every learner with success probability above $1/2$ on every target needs $\Omega(\theta\ln(1/\eps)/(\omega\ln\theta))$ queries in the worst case, even if the distribution, $\pi$ and $\omega$ are known.
\end{itemize}
To our knowledge, Theorem~\ref{thm:lower} is the first lower bound for this active problem. Table~\ref{tab:bounds} lists the bounds.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Setting & Previous best bound~\cite{src} & This paper\\
\midrule
$\pi$ known & $\theta^2 d/\omega$ & $\theta d/\omega$\\
$\pi$ unknown, $w\le\omega$ known & $\theta^2 d/\omega+\theta d/(\pi^2\omega)$ & $\theta d/w$\\
$\pi,\omega$ unknown, $\pi\ge\eps$ & $\theta^2 d/\omega+\theta d/(\pi^2\omega)$ & $\theta d/\omega$\\
$\pi,\omega$ unknown, $0<\pi<\eps$ & $\theta^2 d/\omega+\theta d/(\pi^2\omega)$ & $(\theta d/\omega)\cdot(\eps/\pi)$\\
lower bound, $d=1$ & & $\theta/\omega$\\
\bottomrule
\end{tabular}
\caption{Label complexity for constant $\delta$, with factors logarithmic in $\theta$, $1/\eps$ and $1/\pi$ suppressed. The bound of~\cite{src} in the second row is the one for unknown $\pi$ and $\omega$.}
\label{tab:bounds}
\end{table}

\paragraph{Where one factor $\theta$ is saved.}
The upper bounds come from a tighter count in the argument of~\cite{src}. Let $V$ be the current version space, let $\Delta$ be the mass of its disagreement region, and let $p$ be the probability of the label $1$ inside this region. The analysis in~\cite{src} asks for relative error $1/(8\theta)$ on the positive points of the region. This takes about $d\theta$ positive answers, and each of them costs $1/(p\omega)\le4\theta/\omega$ queries. For the next step, however, only the \emph{absolute} missed mass has to be small, of order $\Delta/\theta$. This is relative error of order $1/(\theta p)$ on the positive points, which takes about $d\theta p$ positive answers. The factor $p$ cancels:
\[
d\theta p\cdot\frac1{p\,\omega}=\frac{d\theta}{\omega}.
\]
In the proof $p$ does not even appear. We toss the coin of every queried point, also of the negative ones, and apply the $\eps$-net theorem to the points with successful coins.

\paragraph{Scope and limits.}
The comparison refers to version~1 of~\cite{src}. The setting is realizable, the distribution is continuous (it has no atoms), and the unlabeled pool is free, as in~\cite{src}. The masses of sets under the distribution are treated as known (see Section~\ref{sec:prelim}). The learner knows $\theta$, or an upper bound that then takes its place. The lower bound is for VC dimension $1$, and there is a logarithmic gap between the bounds ($\ln\theta$ above against $1/\ln\theta$ below, apart from the terms $\ln\ln(1/\eps)$ and $\ln(1/\delta)$). The agnostic setting and discrete distributions are not treated. For $\pi<\eps$ and unknown $\omega$ we do not show that the factor $\eps/\pi$ in Theorem~\ref{thm:three} is necessary.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Model~\cite{src}.}
Let $\DD$ be a distribution on a domain $\X$ without atoms, and let $\H$ be a class of functions $\X\to\{0,1\}$ of VC dimension $d$. We identify a function $h$ with the set $\{x:h(x)=1\}$ and write $\Pr[h]$ for its mass; $\Pr$ without further specification refers to $x\sim\DD$. The target $\ell$ belongs to $\H$. The learner has access to an unlimited sequence of unlabeled points drawn independently from $\DD$ (the pool) and may query points of the pool. To each point $x$ belongs an independent coin with success probability $\omega\in(0,1]$. A query of $x$ returns ``positive'' if $\ell(x)=1$ and the coin succeeds, and $\star$ otherwise. The learner outputs a hypothesis $h$, and its error is $\err(h)=\Pr[h(x)\ne\ell(x)]$. The aim is $\err(h)\le\eps$ with probability at least $1-\delta$, where $0<\delta<1$ and, throughout, $0<\eps\le1/2$. Only queries are counted. Let $\pi=\Pr[\ell]$.

Since the pool is free, the masses under $\DD$ of sets that are determined by $\H$ and by the points seen so far are treated as known. Algorithm~1 of~\cite{src} does the same for the mass of the disagreement region, while the algorithm for unknown $\pi$ in~\cite{src} estimates such masses from pool points. For a set $A$ of positive mass the learner can draw from $\DD(\cdot\mid A)$ by discarding the pool points outside $A$. As $\DD$ has no atoms, all points drawn are distinct with probability $1$, so each query tosses a fresh coin. We make the usual measurability assumptions.

\paragraph{Disagreement coefficient.}
Let $\rho(h,h')=\Pr[h(x)\ne h'(x)]$. For $V\subseteq\H$ let $\DIS(V)$ be the set of all $x$ on which two members of $V$ differ, and for $h\in\H$, $r>0$ let $B(h,r)=\{h'\in\H:\rho(h,h')\le r\}$. As in~\cite{src,hanneke07}, let
\[
\theta=\sup_{h\in\H,\ r>0}\frac{\Pr[\DIS(B(h,r))]}{r},\qquad\text{and let}\qquad
\theta_\eps=\max\Big\{1,\ \sup_{h\in\H,\ r\ge\eps}\frac{\Pr[\DIS(B(h,r))]}{r}\Big\}.
\]
We assume that $\H$ contains two hypotheses at positive distance; otherwise every hypothesis has error $0$. Then $d\ge1$. Moreover $\theta\ge1$, because for $r=\rho(h,h')>0$ the region $\DIS(B(h,r))$ contains the set where $h$ and $h'$ differ. Hence $1\le\theta_\eps\le\theta$. Statements that involve $\theta$ are for $\theta<\infty$.

For $h\in\H$ let $\FN(h)=\Pr[\ell(x)=1,h(x)=0]$ and $\FP(h)=\Pr[\ell(x)=0,h(x)=1]$. Then $\err(h)=\FN(h)+\FP(h)$ and
\begin{equation}\label{eq:fpfn}
\FP(h)=\Pr[h]-\pi+\FN(h).
\end{equation}

\paragraph{Classical facts.}
We use Chernoff's bounds in the following form. If $X$ is a sum of independent $\{0,1\}$-valued variables with mean $\mu$, then $\Pr[X\le\mu/2]\le e^{-\mu/8}$, and $\Pr[X\ge2\mu_0]\le e^{-\mu_0/3}$ for every $\mu_0\ge\mu$.

\begin{fact}[$\eps$-net theorem~\cite{behw}]\label{fact:net}
Let $\mathcal R$ be a class of sets of VC dimension at most $d$, where $d\ge1$, let $\emptyset\in\mathcal R$, let $P$ be a probability distribution, and let $a,\delta'\in(0,1)$. If
\[
M\ \ge\ \frac{8d}{a}\log_2\frac{13}{a}+\frac4a\log_2\frac2{\delta'},
\]
then with probability at least $1-\delta'$ a sample of $M$ independent points from $P$ hits every $R\in\mathcal R$ with $P(R)>a$.
\end{fact}

We apply it to the sets $\{x:\ell(x)=1,h(x)=0\}$, $h\in\H$. This class contains $\emptyset$ (take $h=\ell$). Its VC dimension is at most $d$: a set shattered by it lies in $\{\ell=1\}$, and on this set the traces are the complements of the traces of $\H$, so it is shattered by $\H$.

\begin{fact}[Uniform convergence, {\cite[Chapters 12 and 13]{dgl}}]\label{fact:uc}
If $S$ consists of $k\ge d$ independent points from $\DD$, and $\widehat{\Pr}_S$ is the empirical distribution of $S$, then for every $\gamma>0$ the probability that $|\widehat{\Pr}_S[h]-\Pr[h]|>\gamma$ for some $h\in\H$ is at most $8(ek/d)^de^{-k\gamma^2/32}$.
\end{fact}

\section{One round, and unknown positive rate}\label{sec:round}

In this section and in Section~\ref{sec:unknown}, $\tau$ is a number known to the learner with $\tau\ge\theta_\eps$. In particular, one can take $\tau=\theta$ or $\tau=\theta_\eps$. For $\delta'\in(0,1)$ let
\begin{equation}\label{eq:M}
M(\tau,\delta')=\Big\lceil256\,d\,\tau\log_2(416\,\tau)+128\,\tau\log_2\frac2{\delta'}\Big\rceil .
\end{equation}

\begin{lemmaA}
Let $V\subseteq\H$ with $\ell\in V$ and $\Delta=\Pr[\DIS(V)]>0$. Let $0<w\le\omega$ and $M=M(\tau,\delta')$. Query $n=\lceil2M/w\rceil$ fresh points from $\DD(\cdot\mid\DIS(V))$. Let $V'$ be the set of all $h\in V$ with $h=1$ on all points answered ``positive''. Choose $h^*\in V'$ with
\[
\Pr[h^*]\ \le\ \inf_{h\in V'}\Pr[h]+\frac{\Delta}{64\tau},
\qquad\text{and let}\qquad
V''=\Big\{h\in V':\rho(h,h^*)\le\frac{\Delta}{8\tau}\Big\}.
\]
Then, with probability at least $1-2\delta'$, we have $\ell\in V''$ and $\err(h)\le\Delta/(4\tau)$ for all $h\in V''$. If in addition $\Delta/(4\tau)\ge\eps$, then on the same event $\Pr[\DIS(V'')]\le\Delta/4$.
\end{lemmaA}

\begin{proof}
Toss the coin of every queried point, whatever its label is. The coins are independent of the points. So, given the coins, the points with successful coins are independent draws from $\DD(\cdot\mid\DIS(V))$. Their number has the distribution $\Bin(n,\omega)$ with mean $n\omega\ge2M$. By Chernoff's bound it is less than $M$ with probability at most $e^{-n\omega/8}\le e^{-M/4}\le\delta'$, since $M\ge128\log_2(2/\delta')$.

Suppose that there are at least $M$ successful coins. We apply Fact~\ref{fact:net} with $a=1/(32\tau)$ to $\DD(\cdot\mid\DIS(V))$, the first $M$ points with successful coins, and the sets $\{\ell=1,h=0\}$; the choice~\eqref{eq:M} is exactly the required sample size. With probability at least $1-\delta'$, every such set of conditional mass larger than $1/(32\tau)$ contains one of these points. At such a point the answer is ``positive'' while $h=0$, so $h\notin V'$. For $h\in V$ the set $\{\ell=1,h=0\}$ is contained in $\DIS(V)$, because $\ell\in V$. Therefore
\[
\FN(h)\le\frac{\Delta}{32\tau}\qquad\text{for all }h\in V'.
\]
A point answered ``positive'' has label $1$, so $\ell\in V'$ and $\Pr[h^*]\le\pi+\Delta/(64\tau)$. By~\eqref{eq:fpfn}, $\FP(h^*)\le\FN(h^*)+\Delta/(64\tau)$, and hence
\[
\rho(\ell,h^*)=\err(h^*)\le2\cdot\frac{\Delta}{32\tau}+\frac{\Delta}{64\tau}=\frac{5\Delta}{64\tau}<\frac{\Delta}{8\tau}.
\]
So $\ell\in V''$. For $h\in V''$ the triangle inequality gives $\err(h)\le\frac{\Delta}{8\tau}+\frac{5\Delta}{64\tau}=\frac{13\Delta}{64\tau}<\frac{\Delta}{4\tau}$. Thus $V''\subseteq B(\ell,r)$ with $r=\Delta/(4\tau)$. If $r\ge\eps$, the definition of $\theta_\eps$ gives $\Pr[\DIS(V'')]\le\theta_\eps r\le\Delta/4$.
\end{proof}

The positive rate $\pi$ is not used by the learner in Lemma~A, and the probability of the label $1$ inside $\DIS(V)$ plays no role. If this probability is very small, there may be no positive answer at all; then $h^*$ is a hypothesis of nearly minimal mass, which is sufficient.

\begin{theorem}[unknown $\pi$, known $w\le\omega$]\label{thm:one}
Let $0<w\le\omega$ and $\tau\ge\theta_\eps$ be known. Put $K=\lceil\frac12\log_2(1/\eps)\rceil$. There is a learner that does not know $\pi$, makes at most
\[
K\,\Big\lceil\frac{2M}{w}\Big\rceil,\qquad M=M\Big(\tau,\frac{\delta}{2K}\Big)=\Big\lceil256\,d\,\tau\log_2(416\,\tau)+128\,\tau\log_2\frac{4K}{\delta}\Big\rceil,
\]
queries, and has error at most $\eps$ with probability at least $1-\delta$. In particular, with $\tau=\theta$ the number of queries is
\[
O\Big(\frac{\ln(1/\eps)\,\theta\,\big(d\ln2\theta+\ln\ln(1/\eps)+\ln(1/\delta)\big)}{w}\Big),
\]
and the same holds with $\theta$ replaced by $\theta_\eps$.
\end{theorem}

\begin{proof}
Start with $V=\H$. In each round let $\Delta=\Pr[\DIS(V)]$. If $\Delta=0$, output any $h\in V$. Otherwise perform the step of Lemma~A with $\delta'=\delta/(2K)$ to obtain $V''$. If $\Delta/(4\tau)\le\eps$, output any $h\in V''$. If not, replace $V$ by $V''$ and start the next round. If more than $K$ rounds would be needed, or $V'$ is empty, stop with an arbitrary output.

The version space at the start of a round is determined by the past, and the points of the round are fresh, so Lemma~A applies conditionally on the past as long as $\ell\in V$. By a union bound, with probability at least $1-2K\delta'=1-\delta$ the conclusions of Lemma~A hold in each of the first $K$ rounds that take place. On this event $\ell\in V$ always. If the output is made with $\Delta=0$, its error is $0$, and otherwise it is at most $\Delta/(4\tau)\le\eps$.

It remains to bound the number of rounds. In a round that is not the last one, $\Delta/(4\tau)>\eps$, and the mass of the disagreement region drops by a factor of at least $4$. So in round $i$ we have $\Delta\le4^{-(i-1)}$. If round $i$ is not the last one, then $4^{-(i-1)}\ge\Delta>4\tau\eps\ge4\eps$, that is, $i<\frac12\log_2(1/\eps)$. Hence there are at most $K$ rounds.

For the asymptotic form note that $K\le\log_2(1/\eps)$ for $\eps\le1/2$, that $M/w\ge1$, and that $d\ln2\theta\ge\ln2$, while $\ln\ln(1/\eps)\ge\ln\ln2>-0.37$; so the constants and $\ln K$ are absorbed.
\end{proof}

\section{Known positive rate: the algorithm of [1]}\label{sec:known}

We recall Algorithm~1 of~\cite{src}. It knows $\pi$ and $\theta$. Let
\[
\gamma=\frac{\eps}{8\theta},\qquad k=\Big\lceil\frac{128\,(d\ln(128/\gamma)+\ln(8/\delta))}{\gamma^2}\Big\rceil .
\]
Draw a set $S$ of $k$ unlabeled points and put $V_0=\{h\in\H:\widehat{\Pr}_S[h]\le\pi+\gamma\}$. Then go through further pool points one by one and query a point if it lies in $\DIS(V_t)$, where $V_t$ is the version space after $t$ queries. If the answer is ``positive'', delete all $h$ with $h=0$ at this point. As soon as $\Pr[\DIS(V_t)]\le\eps$, return any member of $V_t$. In~\cite{src} this test is written after each query. We also make it once before the first query, so that the algorithm returns if $\Pr[\DIS(V_0)]=0$, where no query would ever be made; if $0<\Pr[\DIS(V_0)]\le\eps$, the version without this first test returns after one query, and the bound below holds for it as well. The algorithm does not use $\omega$.

\begin{theorem}[known $\pi$]\label{thm:two}
Put $N=\lceil\log_2(1/\eps)\rceil$ and
\[
M_2=\Big\lceil128\,d\,\theta\log_2(208\,\theta)+64\,\theta\log_2\frac{8N}{\delta}\Big\rceil .
\]
With probability at least $1-\delta$, Algorithm~1 of~\cite{src} returns a hypothesis with error at most $\eps$ after at most $N\lceil2M_2/\omega\rceil$ queries. This is
\[
O\Big(\frac{\ln(1/\eps)\,\theta\,\big(d\ln2\theta+\ln\ln(1/\eps)+\ln(1/\delta)\big)}{\omega}\Big).
\]
\end{theorem}

\begin{proof}
\emph{The initial class.} We show that with probability at least $1-\delta/2$,
\begin{equation}\label{eq:uc}
|\widehat{\Pr}_S[h]-\Pr[h]|\le\gamma\qquad\text{for all }h\in\H .
\end{equation}
Let $x=\ln(128/\gamma)$ and $y=\ln(8/\delta)/d$, so that $k\gamma^2/32\ge4d(x+y)$. Rounding up at most doubles $k$, so $ek/d\le256e(x+y)/\gamma^2$. Since $\ln(256e)<6.6<2\ln128$ and $\ln(x+y)\le x+y$, we get $\ln(ek/d)\le2x+(x+y)=3x+y$. By Fact~\ref{fact:uc} the probability that~\eqref{eq:uc} fails is at most $8e^{d(3x+y)-4d(x+y)}\le8e^{-3dy}=8(\delta/8)^3\le\delta/2$. On the event~\eqref{eq:uc} we have $\ell\in V_0$ and $\Pr[h]\le\pi+2\gamma$ for all $h\in V_0$. As $\ell$ is never deleted, $\ell\in V_t$ for all $t$. Hence the returned hypothesis has error at most $\Pr[\DIS(V_t)]\le\eps$, and it remains to count the queries.

\emph{Blocks.} We divide the run into blocks. Let $V$ be the version space at the start of a block, and suppose that $\Delta=\Pr[\DIS(V)]>\eps$. Let $z_1,z_2,\dots$ be the pool points from then on that lie in $\DIS(V)$. They are independent draws from $\DD(\cdot\mid\DIS(V))$; let $c_1,c_2,\dots$ be their coins. The block ends when $n=\lceil2M_2/\omega\rceil$ of these points have passed, or when the algorithm returns. The disagreement region only shrinks. So the points outside $\DIS(V)$ are not queried, and the block contains at most $n$ queries.

Suppose that the algorithm does not return within the block, and let $W$ be the version space at its end. Then
\begin{equation}\label{eq:stream}
W=\{h\in V:\ h(z_i)=1\text{ for all }i\le n\text{ with }\ell(z_i)=1\text{ and }c_i\text{ successful}\}.
\end{equation}
Indeed, if $z_i$ is queried, the algorithm deletes exactly the hypotheses with $h(z_i)=0$ if $\ell(z_i)=1$ and $c_i$ is successful. If $z_i$ is not queried, it lies outside the disagreement region of the version space at that time. All hypotheses of this version space then agree with $\ell$ at $z_i$, so the condition for $z_i$ in~\eqref{eq:stream} would not delete any of them. Thus $W$ is the same as if all $n$ points had been queried.

\emph{Progress in one block.} The right-hand side of~\eqref{eq:stream} depends only on $n$ independent points and their coins. As in the proof of Lemma~A, with $\delta'=\delta/(4N)$, at least $M_2$ coins are successful except with probability at most $e^{-M_2/4}\le\delta'$, and Fact~\ref{fact:net} with $a=1/(16\theta)$ shows that, except with probability at most $\delta'$, we have $\FN(h)\le\Delta/(16\theta)$ for all $h\in W$. By~\eqref{eq:fpfn}, $\FP(h)\le\FN(h)+2\gamma$, so
\[
\err(h)\ \le\ \frac{\Delta}{8\theta}+2\gamma\ =\ \frac{\Delta}{8\theta}+\frac{\eps}{4\theta}\ <\ \frac{3\Delta}{8\theta}\qquad\text{for all }h\in W .
\]
So $W\subseteq B(\ell,3\Delta/(8\theta))$, and by the definition of $\theta$ we have $\Pr[\DIS(W)]\le\frac38\Delta$.

\emph{Number of blocks.} By a union bound over~\eqref{eq:uc} and the first $N$ blocks, with probability at least $1-\delta/2-2N\delta'=1-\delta$ all these statements hold. Then after $N$ complete blocks the mass of the disagreement region would be at most $(3/8)^N\le2^{-N}\le\eps$. So the algorithm returns during the first $N$ blocks. The asymptotic form follows as in Theorem~\ref{thm:one}.
\end{proof}

\begin{remark}\label{rem:theta}
The last step of the proof uses a ball of radius $3\Delta/(8\theta)$, which can be smaller than $\eps$, because the algorithm stops only when $\Delta\le\eps$. So Theorem~\ref{thm:two} is stated for $\theta$, the supremum over all $r>0$, and not for $\theta_\eps$. The following example shows that this matters for Algorithm~1. Let $\H$ consist of $m\ge4$ disjoint sets of mass $2\eps/m$ each. Then $d=1$. All hypotheses have the same mass $\pi$, so on the event~\eqref{eq:uc} we have $V_0=\H$, and the disagreement region has mass $2\eps$ until the first positive answer. Each query up to then is answered ``positive'' with probability $\omega/m$, so $m/\omega$ queries are needed on average for the first positive answer. Two hypotheses have distance $4\eps/m\le\eps$, so $\theta_\eps=2$ for every $m\ge4$, whereas $\theta=m/2$. In Theorem~\ref{thm:one} the stopping rule is different, and $\theta_\eps$ is sufficient.
\end{remark}

\section{Unknown positive rate and unknown coin bias}\label{sec:unknown}

If $\omega$ is unknown as well, we first look for a number $w\le\omega$ that is not much smaller than $\omega$, and then apply Theorem~\ref{thm:one}. The search uses the hypotheses of small mass at each scale $2^{-j}$. As before, $\tau\ge\theta_\eps$ is known to the learner. Let
\[
\beta=\min\Big\{1,\frac{\pi}{\eps}\Big\},\qquad J=\Big\lceil\log_2\frac1\eps\Big\rceil,\qquad K=\Big\lceil\frac12\log_2\frac1\eps\Big\rceil,
\]
\[
m=\Big\lceil76\,d+8\log_2\frac{12(J+1)}{\delta}\Big\rceil,\qquad
A=3K\,M\Big(\tau,\frac{\delta}{4K}\Big).
\]
For $0<w\le1$ the learner of Theorem~\ref{thm:one} with $\delta/2$ in place of $\delta$ makes at most $K\lceil2M/w\rceil\le A/w$ queries, where $M=M(\tau,\delta/(4K))$, since $M/w\ge1$.

\begin{theorem}[unknown $\pi$ and $\omega$]\label{thm:three}
Let $\pi>0$. There is a learner that knows neither $\pi$ nor $\omega$, nor whether $\pi\ge\eps$, that has error at most $\eps$ with probability at least $1-\delta$ and makes on the same event at most
\[
2\max\Big\{\frac{12\,(J+1)\,m\,\tau}{\omega\beta},\ \frac{16A}{\omega\beta}+1\Big\}
\]
queries. With $\tau=\theta$ this is
\[
O\Big(\frac{\ln(1/\eps)\,\theta\,\big(d\ln2\theta+\ln\ln(1/\eps)+\ln(1/\delta)\big)}{\omega\,\beta}\Big),
\]
and the same holds with $\theta$ replaced by $\theta_\eps$. For $\pi\ge\eps$ we have $\beta=1$.
\end{theorem}

\begin{proof}
\emph{The scales.} For $0\le j\le J$ let $G_j=\{h\in\H:\Pr[h]\le2^{-j}\}$ and let $U_j$ be the union of the sets in $G_j$. We omit the scales with $\Pr[U_j]=0$. We claim
\begin{equation}\label{eq:U}
\Pr[U_j]\le3\tau2^{-j}.
\end{equation}
Fix $f\in G_j$. For $g\in G_j$ we have $\rho(f,g)\le\Pr[f]+\Pr[g]\le2^{1-j}$, so $G_j\subseteq B(f,2^{1-j})$. Every $x\in U_j$ with $f(x)=0$ lies in $\DIS(G_j)$. Since $J<\log_2(1/\eps)+1$, we have $2^{1-j}\ge2^{1-J}>\eps$. Therefore $\Pr[U_j]\le2^{-j}+\theta_\eps2^{1-j}\le3\tau2^{-j}$.

\emph{Exploration at one scale.} At scale $j$ the learner queries fresh points from $\DD(\cdot\mid U_j)$ until $m$ positive answers have arrived. Let $n_j$ be the number of queries used, and then call the scale \emph{finished}. Let
\[
\kappa_j=\omega\Pr[\ell(x)=1,\,x\in U_j],\qquad q_j=\frac{\kappa_j}{\Pr[U_j]},\qquad \est_j=\frac{m\Pr[U_j]}{n_j}.
\]
Each query is answered ``positive'' with probability $q_j$. If $q_j=0$, the scale never finishes. A finished scale \emph{passes} if some $h\in G_j$ contains all $m$ points answered ``positive''. In this case put $w_j=2^{j-2}\est_j$.

\emph{Good events.} Let $\delta''=\delta/(6(J+1))$, so that $m\ge76d+8\log_2(2/\delta'')$. Consider the scales with $q_j>0$, with their exploration continued until they finish.
\begin{enumerate}
\item[(i)] $n_j\le2m/q_j$. If this fails, there are fewer than $m$ positive answers among the first $\lfloor2m/q_j\rfloor$ queries, a number with mean $\mu\ge2m-1$. As $m-1\le\mu/2$, the probability is at most $e^{-(2m-1)/8}\le\delta''$.
\item[(ii)] $n_j\ge m/(2q_j)$. If this fails, there are at least $m$ positive answers among the first $\lfloor m/(2q_j)\rfloor$ queries, a number with mean at most $m/2$. The probability is at most $e^{-m/6}\le\delta''$.
\item[(iii)] Every $h\in\H$ that contains all $m$ points answered ``positive'' at scale $j$ satisfies $\Pr[\ell=1,h=0,x\in U_j]\le\frac12\Pr[\ell=1,x\in U_j]$. The $m$ points are independent draws from $\DD(\cdot\mid\ell=1,U_j)$, and $16\log_226<76$. So Fact~\ref{fact:net} with $a=1/2$ shows that this fails with probability at most $\delta''$.
\end{enumerate}
By a union bound, all these events hold for all scales with probability at least $1-3(J+1)\delta''=1-\delta/2$. We assume this from now on. By (i) and (ii), $\kappa_j/2\le\est_j\le2\kappa_j$ for every finished scale.

\emph{Every passing scale gives a valid lower bound.} Suppose that scale $j$ passes with the hypothesis $h\in G_j$. By (iii), $\frac12\Pr[\ell=1,x\in U_j]\le\Pr[\ell=1,h=1,x\in U_j]\le\Pr[h]\le2^{-j}$. So $\kappa_j\le2\omega2^{-j}$, and $w_j\le2^{j-2}\cdot2\kappa_j\le\omega$.

\emph{One scale gives a good lower bound.} Let $j^*$ be the largest $j\le J$ with $\pi\le2^{-j}$; it exists because $\pi\le1$. Then $\ell\in G_{j^*}$ and $\Pr[U_{j^*}]\ge\pi>0$. The hypothesis $\ell$ contains all points answered ``positive'', so scale $j^*$ passes as soon as it is finished. Since $\ell\subseteq U_{j^*}$, we have $\kappa_{j^*}=\omega\pi$. If $j^*<J$, then $\pi2^{j^*}>\frac12$. If $j^*=J$, then $\pi2^{j^*}\ge\pi/\eps$. In both cases $\pi2^{j^*}\ge\beta/2$. Hence
\[
w_{j^*}\ \ge\ 2^{j^*-2}\,\frac{\omega\pi}2\ =\ \frac{\omega\,\pi2^{j^*}}8\ \ge\ \frac{\omega\beta}{16},
\]
and, by (i) and~\eqref{eq:U},
\[
n_{j^*}\ \le\ \frac{2m\Pr[U_{j^*}]}{\omega\pi}\ \le\ \frac{6m\tau}{\omega\,\pi2^{j^*}}\ \le\ \frac{12m\tau}{\omega\beta}.
\]

\emph{The learner.} Explore the scales in turn, one query for each unfinished scale in cyclic order. Let $\wb$ be the largest $w_j$ over the scales that have passed so far, and let $E$ be the number of queries made so far. Stop the exploration as soon as some scale has passed and, in addition, $E\ge A/\wb$ or all scales are finished. Then run the learner of Theorem~\ref{thm:one} on fresh points with $w=\wb$ and with $\delta/2$ in place of $\delta$. As $\wb\le\omega$, its output has error at most $\eps$ with conditional probability at least $1-\delta/2$. In total the failure probability is at most $\delta$.

\emph{Number of queries.} Scale $j^*$ is finished after at most $(J+1)n_{j^*}\le12(J+1)m\tau/(\omega\beta)$ exploration queries, unless the exploration has stopped before. From then on $\wb\ge\omega\beta/16$, so the exploration stops at the latest when $E\ge16A/(\omega\beta)$. Hence
\[
E\ \le\ E_0:=\max\Big\{\frac{12(J+1)m\tau}{\omega\beta},\ \frac{16A}{\omega\beta}+1\Big\}.
\]
The main phase uses at most $A/\wb$ queries. If the exploration stopped because of $E\ge A/\wb$, this is at most $E\le E_0$. If it stopped because all scales were finished, then $j^*$ has passed, and $A/\wb\le16A/(\omega\beta)\le E_0$. So the total number is at most $2E_0$. Finally, $J+1\le3\log_2(1/\eps)$, $m=O(d+\ln\ln(1/\eps)+\ln(1/\delta)+1)$ and $A=O(\ln(1/\eps)\,\tau\,(d\ln2\tau+\ln\ln(1/\eps)+\ln(1/\delta)))$, which gives the asymptotic form.
\end{proof}

For $\pi<\eps$ any hypothesis of mass at most $\eps-\pi$ would be a correct output. However, a small number of positive answers can come from a small $\pi$ or from a small $\omega$. The learner of Theorem~\ref{thm:three} does not try to separate the two cases, and this leads to the factor $\eps/\pi$. If a lower bound $w\le\omega$ is known, Theorem~\ref{thm:one} applies and there is no such factor.

\section{Lower bound}\label{sec:lower}

\begin{theorem}\label{thm:lower}
Let $k\ge8$ be an integer, $\omega\in(0,1]$ and $0<\eps\le1/(8k)$, and put
\[
L=\Big\lfloor\frac{\ln(1/(4\eps))}{\ln(2k)}\Big\rfloor\ \ge\ 1 .
\]
There are a distribution $\DD$ without atoms and a finite class $\H$ of VC dimension $1$ with $k/2\le\theta_\eps\le\theta\le k$, in which all hypotheses have the same mass, such that the following holds. Every learner that for each target in $\H$ has error at most $\eps$ with probability larger than $1/2$ makes, in the worst case, more than
\[
\frac{L\,k}{16\,\omega}\ \ge\ \frac{\theta\ln(1/\eps)}{48\,\omega\ln(4\theta)}
\]
queries. This holds even if the learner knows $\DD$, $\H$, $\pi$ and $\omega$.
\end{theorem}

\paragraph{The instance.}
Consider the complete $k$-ary tree of depth $L$. Its nodes at depth $j$ are the words $(a_1,\dots,a_j)\in[k]^j$, and its leaves are the words of length $L$. To each node $v$ at depth $j\ge1$ belongs a \emph{cell}, an interval in $[0,1]$ of length
\[
\mu_j=\frac1{4k}\,(2k)^{-(j-1)} ,
\]
and all cells are disjoint. This is possible, since the total length is $\sum_{j=1}^Lk^j\mu_j=\frac14\sum_{j=1}^L2^{-(j-1)}\le\frac12$. Let $\DD$ be the uniform distribution on $[0,1]$. For a leaf $x=(x_1,\dots,x_L)$ let $h_x$ be the union of the cells of the $L$ nodes $(x_1,\dots,x_j)$, $1\le j\le L$, on the path to $x$, and let $\H=\{h_x:x\in[k]^L\}$. If desired, one can add to all $h_x$ a common set $R$ of mass at most $1/2$ outside the cells; then $\pi$ can be of constant order, and the proof below does not change.

\paragraph{VC dimension.}
A point of a cell at depth $1$ lies in some but not in all hypotheses, so the VC dimension is at least $1$. Suppose that two points are shattered. They lie in different cells, since points of the same cell always have the same label, and outside the cells the label is constant. As some hypothesis contains both points, one of the two nodes is an ancestor of the other. But then every hypothesis that contains the lower cell also contains the upper one, a contradiction.

\paragraph{Disagreement coefficient.}
Let $x\ne x'$ be leaves whose paths differ for the first time at depth $j$. Then $\rho(h_x,h_{x'})=2\sum_{i=j}^L\mu_i\ge2\mu_j$. Consider a ball $B(h_x,r)$ with at least two members (otherwise its disagreement region is empty), and let $j$ be the smallest depth at which the path of a member differs from that of $x$. Then $r\ge2\mu_j$. All members share the first $j-1$ nodes of the path, so the disagreement region is contained in the cells of the proper descendants of the node $(x_1,\dots,x_{j-1})$. Hence its mass is at most
\[
\sum_{i=j}^Lk^{i-j+1}\mu_i=k\mu_j\sum_{i=j}^L2^{-(i-j)}\le2k\mu_j\le kr .
\]
So $\theta\le k$. For $r=2\mu_L$ the ball $B(h_x,r)$ contains the hypotheses of the $k$ leaves with the same parent as $x$, and its disagreement region has mass at least $k\mu_L=\frac k2r$. From $(2k)^L\le1/(4\eps)$ we get
\begin{equation}\label{eq:muL}
\mu_L=\tfrac12(2k)^{-L}\ge2\eps ,
\end{equation}
so $r\ge4\eps\ge\eps$, and therefore $\theta\ge\theta_\eps\ge k/2$.

\paragraph{The output determines the leaf.}
By~\eqref{eq:muL}, two distinct hypotheses have distance at least $2\mu_L\ge4\eps$. So a given output has error at most $\eps$ for at most one target. We may therefore regard the output as a guess $\hat x\in[k]^L$ of the leaf, which is correct whenever the error is at most $\eps$.

\begin{proof}[Proof of the bound on the number of queries]
Let $N=\lfloor Lk/(16\omega)\rfloor$. Suppose that the learner makes at most $N$ queries for every target. We draw the leaf $x$ uniformly from $[k]^L$ and show that the guess is correct with probability at most $1/2$. Then for some target the success probability is at most $1/2$.

\emph{Conventions.} The pool and the internal randomness of the learner are independent of $x$ and of the coins. We fix them, so that the learner is deterministic. Repeating the query of a point gives no new information, so all queried points are distinct. Let $c_1,c_2,\dots$ be independent coins with success probability $\omega$, independent of $x$, where $c_t$ is the coin of the $t$-th query. For a query outside all cells the answer does not depend on $x$: it is $\star$, or it is given by $c_t$ if the point lies in $R$. We let $v_t$ be the node whose cell contains the $t$-th queried point, with $v_t$ undefined for queries outside the cells. For definiteness we let the learner continue with arbitrary further queries after its output, so that $v_t$ is considered for all $t\ge1$. A query at $v_t$ is answered ``positive'' if and only if $v_t$ is on the path to $x$ and $c_t$ succeeds.

\emph{Stages.} For $1\le i\le L$ let $S_i$ be the first $t$ such that $c_t$ succeeds and $v_t$ is the node $(x_1,\dots,x_i)$ or a descendant of it; let $S_i=\infty$ if there is no such $t$, and $S_0=0$. Clearly $S_0\le S_1\le\dots\le S_L$. For $t<S_i$, a query at a node $v_t$ of depth at least $i$ is answered $\star$, because a positive answer would mean that $c_t$ succeeds and that $v_t$ is on the path, hence equal to or below $(x_1,\dots,x_i)$. The answers to queries at nodes of depth less than $i$ depend only on $x_1,\dots,x_{i-1}$ and the coins. Define the \emph{$i$-th virtual run} as the run of the learner in which all queries at depth at least $i$ are answered $\star$ and all others correctly. Then:
\begin{enumerate}
\item[(a)] The $i$-th virtual run is a function of $x_1,\dots,x_{i-1}$ and the coins. Its queries coincide with those of the real run up to and including query $S_i$, and its answers coincide with the real ones before query $S_i$.
\item[(b)] $S_{i-1}$ is a function of $x_1,\dots,x_{i-1}$ and the coins. For fixed $x_1,\dots,x_{i-1}$ it is a stopping time with respect to the sequence of coins.
\end{enumerate}
Statement (b) is clear for $i=1$. For $i\ge2$ it follows from (a) for $i-1$, since $S_{i-1}$ is the first $t$ at which $c_t$ succeeds and the $t$-th query of the $(i-1)$-st virtual run is at or below $(x_1,\dots,x_{i-1})$.

\emph{Length of a stage.} Let $\mathcal F_{i-1}$ be the information consisting of $x_1,\dots,x_{i-1}$, $S_{i-1}$ and the coins $c_t$ with $t\le S_{i-1}$. It determines $S_1,\dots,S_{i-1}$. Let $n\ge0$ be an integer. We claim that on $\{S_{i-1}<\infty\}$
\begin{equation}\label{eq:stage}
\Pr[S_i\le S_{i-1}+n\mid\mathcal F_{i-1}]\le\frac{1+n\omega}{k}.
\end{equation}
Condition on $x_1,\dots,x_{i-1}$ and on all coins. By (a) and (b), $s=S_{i-1}$ and the nodes $v'_t$ of the $i$-th virtual run are then fixed, and $x_i$ is uniform on $[k]$. If $S_i\le s+n$, then for $t=S_i$ the coin $c_t$ succeeds, $s\le t\le s+n$, and $v'_t$ is at or below $(x_1,\dots,x_i)$. Each $v'_t$ is at or below at most one node $(x_1,\dots,x_{i-1},a)$ with $a\in[k]$. So the conditional probability of $S_i\le s+n$ is at most $1/k$ times the number of successful coins $c_t$ with $\max\{s,1\}\le t\le s+n$. This number is at most $1$ plus the number of successful coins with $s<t\le s+n$. By (b) the coins after time $s$ are independent of $\mathcal F_{i-1}$, so the expectation of the latter number given $\mathcal F_{i-1}$ is $n\omega$. This proves~\eqref{eq:stage}.

\emph{Long stages.} Call stage $i$ \emph{long} if $S_{i-1}=\infty$ or $S_i-S_{i-1}>k/(4\omega)$. By~\eqref{eq:stage} with $n=\lfloor k/(4\omega)\rfloor$ and by $k\ge8$, given $\mathcal F_{i-1}$ stage $i$ is long with probability at least $1-\frac1k-\frac14\ge\frac58$. Whether the stages $1,\dots,i-1$ are long is determined by $\mathcal F_{i-1}$. Hence the number $Z$ of long stages stochastically dominates $\Bin(L,\frac58)$. If $S_L\le N$, then $Z\cdot k/(4\omega)\le N\le Lk/(16\omega)$, so $Z\le L/4$. For $L\le3$ this means $Z=0$, which has probability at most $(3/8)^L\le\frac38$. For $L\ge4$ Hoeffding's inequality gives the bound $e^{-2L(5/8-1/4)^2}=e^{-9L/32}\le e^{-9/8}<\frac38$. So
\[
\Pr[S_L\le N]\le\tfrac38 .
\]

\emph{The last stage.} Let $\hat y$ be the last coordinate of the guess in the $L$-th virtual run, with $\hat y=1$ if this run gives no output within $N$ queries. By (a) it is a function of $x_1,\dots,x_{L-1}$ and the coins, while $x_L$ is uniform on $[k]$ given these quantities. So $\Pr[\hat y=x_L]=\frac1k\le\frac18$. If $S_L>N$, then by (a) all answers up to the output coincide in the real run and in the $L$-th virtual run, and so does the guess. Therefore
\[
\Pr[\hat x=x]\ \le\ \Pr[S_L\le N]+\Pr[S_L>N,\ \hat y=x_L]\ \le\ \tfrac38+\tfrac18=\tfrac12 .
\]

\emph{The rate.} Since $\lfloor u\rfloor\ge u/2$ for $u\ge1$, and $\ln(1/(4\eps))\ge\frac23\ln(1/\eps)$ for $\eps\le1/64$, we have $L\ge\ln(1/\eps)/(3\ln2k)$. With $\theta\le k$ and $2k\le4\theta$ this gives $Lk/(16\omega)\ge\theta\ln(1/\eps)/(48\,\omega\ln4\theta)$.
\end{proof}

\section{Discussion}

\paragraph{Comparison of the bounds.}
For $d=1$, constant $\delta<1/2$ and known $\omega$, Theorems~\ref{thm:one} and~\ref{thm:lower} together show that the worst-case number of queries over all instances with disagreement coefficient of order $\theta$, in the range $\eps\le1/(16\theta)$, is between
\[
\Omega\Big(\frac{\theta\ln(1/\eps)}{\omega\ln\theta}\Big)\qquad\text{and}\qquad O\Big(\frac{\theta\ln(1/\eps)\,(\ln2\theta+\ln\ln(1/\eps))}{\omega}\Big).
\]
So the exponent of $\theta$ is $1$, and the dependence on $\omega$ is $1/\omega$. The gap is a factor $\ln^2\theta$, up to a constant, if $\ln\ln(1/\eps)=O(\ln\theta)$. In the tree the masses of the cells shrink by the factor $2k$ from one level to the next. This keeps $\theta\le k$ and limits the depth to about $\ln(1/\eps)/\ln(2k)$, which is the origin of the factor $1/\ln\theta$. The dependence on $d$ of the lower bound is not treated.

\paragraph{Why no term in $1/\pi$ appears.}
The error is measured absolutely. For small $\pi$, error $\eps$ on the whole domain corresponds to the larger relative error $\eps/\pi$ on the positive points, so fewer positive answers are needed, and this compensates for their lower frequency. The same effect is visible without active choices. Suppose that $w\le\omega$ is known, and query $O((d\ln(1/\eps)+\ln(1/\delta))/(w\eps))$ random pool points. As in Lemma~A, with $a=\eps/4$ and slack $\eps/4$ in the choice of $h^*$, one obtains with probability at least $1-\delta$ that $\err(h^*)\le2\cdot\frac\eps4+\frac\eps4<\eps$, for every $\pi$. Section~6 of~\cite{src} quotes from~\cite{passive} the passive lower bounds $\Omega((d+\ln(1/\delta))/\eps)$ for the number of positive examples and $\Omega((d+\ln(1/\delta))/(\pi\eps))$ for the number of pool examples. For $\pi$ of constant order these have the same dependence on $d$ and $\eps$ as the bound just described, up to a logarithmic factor.

\paragraph{The number of positive answers.}
A procedure that waits in every round for a fixed number, about $d\theta$, of positive answers can need of order $d\theta^2/\omega$ queries per round, namely if only a fraction of order $1/\theta$ of the disagreement region is positive. Fixing the number of queries instead, as in Lemma~A, avoids this. Algorithm~1 of~\cite{src} has no such parameter: it queries until the disagreement region is small, and the count in Theorem~\ref{thm:two} concerns only its analysis. The procedure of Theorem~\ref{thm:three} is different from the one in~\cite{src} for unknown $\pi$ and $\omega$, and we make no statement about the latter.

\paragraph{Limits.}
We made no attempt to find the best constants. All upper bounds use $\theta$, or an upper bound for it, as an input, and treat the masses of sets under $\DD$ as known. The correct power of $\ln\theta$, the dependence of the lower bound on $d$, and the question whether the factor $\eps/\pi$ is necessary for $\pi<\eps$ and unknown $\omega$ remain open here. The agnostic setting and distributions with atoms, which are named in~\cite{src} as further directions, are not treated.

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}